\documentclass[a4paper,11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
pdfauthor={Yexu Xing},
pdftitle={Sharp index bounds for geodesics on Kummer K3 surfaces},
pdfsubject={Independent exceptional areas and the Morse index near the orbifold limit}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\partial\bar\partial}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\arsinh}{arsinh}
\newcommand{\eps}{\varepsilon}
\newcommand{\gEH}{g_{\mathrm{EH}}}
\newcommand{\reg}{Y_{\mathrm{reg}}}
\DeclareMathOperator{\tr}{tr}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\secs}{\operatorname{sec}}
\newcommand{\dv}{\mathcal D_v}

\title{Sharp index bounds for geodesics\\on Kummer K3 surfaces}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
Consider the Ricci-flat metrics on a Kummer K3 surface obtained by resolving a fixed flat complex two-torus modulo the sign involution. The sixteen exceptional areas may tend to zero at independent rates. If their maximum~$T$ is sufficiently small and their minimum is~$m$, every nonconstant closed geodesic of length~$L$ has Morse index between~$\max\{1,cT^2L\}$ and~$Cm^{-1/2}L$. Every geodesic segment of length~$L$ has fixed-endpoint index at least~$\lfloor cT^2L\rfloor$. Both powers in the closed-geodesic bounds are sharp for the square torus with equal exceptional areas~$t$. In that family the infimum and supremum of first conjugate times have orders~$\sqrt t$ and~$t^{-2}$, respectively. The proof combines uniform estimates for the metrics with a pole calculation for fourth derivatives of a periodic Green potential. These derivatives detect curvature along every regular straight segment in the flat limit.
\end{abstract}

\section{Index bounds near the orbifold limit}\label{sec:intro}

Let~$A=\C^2/\Gamma$ be a fixed flat complex two-torus. We choose unitary coordinates on the cover, so~$\Gamma$ is any full lattice and~$\omega_0=(\ii/2)\sum_{j=1}^2 dz_j\wedge d\bar z_j$. Write~$X\to Y=A/\{\pm1\}$ for the minimal resolution and~$\kappa$ for the pullback of the flat class. Denote the exceptional curves by~$E_j$ and their Poincar\'e duals by~$[E_j]$. For~$\mathbf t=(t_1,\ldots,t_{16})\in(0,\infty)^{16}$ set
\begin{equation}\label{eq:class}
\alpha_{\mathbf t}=\kappa-\frac12\sum_{j=1}^{16}t_j[E_j]\,,\qquad
T=\max_j t_j\,,\qquad m=\min_j t_j\,.
\end{equation}
For sufficiently small~$T$ the class~$\alpha_{\mathbf t}$ is K\"ahler by the construction in Section~\ref{sec:models}. Write~$\omega_{\mathbf t}$ for its unique Ricci-flat K\"ahler representative~\cite[Theorem~2]{Yau} and~$g_{\mathbf t}$ for the associated metric. Since~$E_j\cdot E_k=-2\delta_{jk}$ and~$\kappa\cdot E_j=0$, the area of~$E_j$ is~$t_j$.

We take the Morse index of the energy~$\tfrac12\int|\dot\gamma|^2\,ds$ on a fixed parameter interval. It is the maximal dimension of a real subspace of~$H^1$ vector fields along~$\gamma$ on which the second variation, or index form, is negative definite. For~$\ind_D$ the fields vanish at both ends. For~$\ind_{\rm per}$ the curve is closed and the field values agree at the ends of a period. A closed geodesic is unstable if~$\ind_{\rm per}>0$. We use unit speed unless otherwise specified and call a closed geodesic prime if it is not an iterate of a shorter one.

\begin{theorem}\label{thm:bounds}
There are constants~$c,C,T_0>0$ depending only on the fixed flat torus such that whenever~$0<T<T_0$, every unit-speed~$g_{\mathbf t}$-geodesic segment~$\gamma$ of length~$L$ satisfies
\begin{equation}\label{eq:dir}
\ind_D(\gamma)\geq\lfloor cT^2 L\rfloor\,.
\end{equation}
Every nonconstant closed~$g_{\mathbf t}$-geodesic of length~$L$, including every iterate, satisfies
\begin{equation}\label{eq:per}
\max\{1,cT^2L\}\leq\ind_{\rm per}(\gamma)\leq C m^{-1/2}L\,.
\end{equation}
\end{theorem}

In particular, every nonconstant closed geodesic on~$(X,g_{\mathbf t})$ is unstable once~$T$ is small. The constants are uniform even as~$m/T\to0$. The next theorem gives matching examples in the equal-area family.

\newpage
\begin{theorem}\label{thm:sharp}
Let~$A=(\C/(\Z+\ii\Z))^2$ with its standard flat metric. On the associated Kummer surface~$(X,g_{\mathbf t})$, set~$t_j=t$ for all~$j$. There exist~$c_1,C_1>0$ such that the following hold for all sufficiently small~$t>0$.
\begin{enumerate}
\item There are prime closed geodesics of arbitrarily large length~$L$ with~$\ind_{\rm per}\leq C_1t^2L$. There is a segment of length at least~$c_1t^{-2}$ with positive definite fixed-endpoint index form.
\item There is a closed geodesic in an exceptional curve such that each of its iterates satisfies~$\ind_{\rm per}\geq c_1t^{-1/2}L$, where~$L$ is the length of that iterate.
\end{enumerate}
\end{theorem}

Thus both powers in~\eqref{eq:per} are sharp even within a single one-parameter family. Sections~\ref{sec:index} and~\ref{sec:sharp} prove Theorems~\ref{thm:bounds} and~\ref{thm:sharp}, respectively.

Along a geodesic, a time~$s>0$ is conjugate to zero if a nonzero Jacobi field vanishes at both~$0$ and~$s$. Its multiplicity is the dimension of the space of Jacobi fields vanishing at these two times. For~$u$ in the unit tangent bundle~$S_{g_{\mathbf t}}X$ let~$\tau(u)$ be the first positive time conjugate to zero along the geodesic with initial velocity~$u$, or~$+\infty$ if none exists.

\begin{corollary}\label{cor:conj}
Under the hypotheses of Theorem~\ref{thm:bounds}, along every unit-speed geodesic~$\gamma\colon[0,\infty)\to X$, each interval~$[a,a+L)$ with~$a,L>0$ contains at least~$\lfloor cT^2L\rfloor$ times conjugate to time zero, counted with multiplicity. In the square family of Theorem~\ref{thm:sharp},
\begin{equation}\label{eq:times}
\inf_{|u|=1}\tau(u)\asymp\sqrt t\,,\qquad
\sup_{|u|=1}\tau(u)\asymp t^{-2}\,.
\end{equation}
\end{corollary}

The infimum and supremum range over all base points and directions, and~$\asymp$ means comparability up to positive constants independent of~$t$. We prove the corollary at the end of Section~\ref{sec:sharp}.

\paragraph{Previous results.}
Bourguignon~\cite[\S0.1, Theorem~2.9]{B} proved that on a compact simply connected Riemannian four-manifold with holonomy contained in~$\mathrm{Sp}(1)$, no nonconstant closed geodesic locally minimizes energy. This includes all Ricci-flat K\"ahler K3 surfaces. A constant-speed local minimum of length would also minimize energy locally by Cauchy--Schwarz. Thus Bourguignon's result already excludes the local minima predicted for K3 surfaces by Gao and Douglas~\cite[Conjecture~1]{GD}. Can a nonconstant closed geodesic still have nonnegative second variation? Oliveira~\cite[Example~6]{O} illustrates the distinction on a noncompact hyperk\"ahler four-manifold. Theorem~\ref{thm:bounds} rules out this possibility for the Kummer metrics considered here.

Under a bounded-ratio hypothesis, Lye~\cite[Assumption~2.8, Theorems~3.1 and 3.4]{Lye} showed that nonconstant closed geodesics of index zero avoid a neighborhood of the exceptional set that depends on the metric. He also ruled out confinement of any such geodesic to a single Eguchi--Hanson patch. In the square family he found points where the full curvature tensor vanishes~\cite[Theorem~5.4]{Lye}. Oliveira's preprint~\cite[\S2.4]{O} discusses positive-index closed geodesics near the exceptional curves. The claim of an index-zero example reported in~\cite[\S2.2]{O} cites Lye's thesis. Lye~\cite[\S7.1]{Lye} identifies an error in the argument for flatness of the torus in that construction.

\paragraph{From areas to index.}
The estimates of Lye~\cite[Assumption~2.8 and Theorem~2.9]{Lye} impose a bound on the ratio of the largest and smallest parameters. Jiang~\cite[Theorem~3.7.2]{Jiang} uses weighted H\"older spaces for a one-parameter construction. In Sections~\ref{sec:models} and~\ref{sec:inverse} we allow the flat Hermitian form in each local model to vary. After separating the constant and quadratic terms, the inverse estimate is uniform even when~$m/T$ tends to zero.

On compact subsets of the regular locus the curvature is~$O(T^2)$. The first curvature term involves fourth derivatives of a periodic Green potential. Its sources have nonnegative weights, some of which may disappear. In Section~\ref{sec:limit} we complexify a line parameter and show that a single surviving lattice coset forces a pole. This rules out vanishing on any straight segment. Near an exceptional curve the rescaled local model supplies the curvature instead.

In dimension four the hyperk\"ahler structure turns nonvanishing curvature into a positive sectional curvature in a plane containing the velocity. We find such a plane along a short arc in each unit interval. Local perturbations of three parallel fields on these arcs decrease the sum of their index forms. On a sufficiently long segment this decrease exceeds the cost of imposing zero boundary values. A totally geodesic torus and an exceptional curve supply the two sharpness examples.

\section{The local models and their quadratic terms}\label{sec:models}

We use three parameters with different geometric roles. Write
\begin{equation*}
b_j=t_j/\pi\,,\qquad \ell_j=\sqrt{b_j}\,,\qquad
\eps=\max_j b_j^2=T^2/\pi^2\,.
\end{equation*}
The parameter~$b_j$ enters the local potential, $\ell_j$ is the length scale of the $j$th exceptional curve, and~$\eps$ controls the metric correction away from the curves. Throughout the proof, $c$ and~$C$ denote positive constants that may change from line to line. Unless otherwise indicated, they depend only on the fixed torus and auxiliary choices made independently of~$\mathbf t$.

\paragraph{Conventions.}
Identify~$\reg=Y\setminus\operatorname{Sing}(Y)$ with~$X\setminus\bigcup_j E_j$. Write~$\partial_a=\partial/\partial z_a$ and~$\partial_{\bar b}=\partial/\partial\bar z_b$. For a real function~$f$ we distinguish the form~$\dd f$ from the matrix~$\cH f=(\partial_a\partial_{\bar b}f)_{a,b=1}^2$. Our conventions for a K\"ahler metric~$g$ with Hermitian matrix~$h$ are
\begin{equation*}
\omega=\frac{\ii}{2}\sum_{a,b}h_{a\bar b}\,dz_a\wedge d\bar z_b\,,\quad
2g(\partial_a,\partial_{\bar b})=h_{a\bar b}\,,\quad
\Delta_g f=4\tr(h^{-1}\cH f)\,.
\end{equation*}
We extend~$g$ complex bilinearly and take~$\Delta_g=\operatorname{div}_g\nabla$. Let~$\Delta_0$ denote the Euclidean Laplacian on~$\C^2$.

\paragraph{The background metric.}
Choose~$\rho>0$ so that the node balls of radius~$4\rho$ are disjoint quotient balls. On each local double cover use coordinates~$z$ centered at the node and put~$u=r^2=|z|^2$. Extend~$r$ by zero on the exceptional curve. Fix a smooth radial cutoff~$\chi$ equal to one for~$r\leq 2\rho$ and zero for~$r\geq3\rho$. The potentials
\begin{equation}\label{eq:EH}
f_b(u)=\sqrt{u^2+b^2}-b\,\arsinh(b/u)\,,\qquad
\widehat\Phi_j=u+\chi(r)(f_{b_j}(u)-u)
\end{equation}
give the background form~$\widehat\omega=(\ii/2)\dd\widehat\Phi_j$ inside the balls and~$\omega_0$ outside, as in~\cite[\S2]{Lye}. Denote its metric by~$\widehat g$ and call~$r\leq2\rho$ the core. In flat coordinates on the punctured core~$\widehat h=\cH f_{b_j}$. The tangential and radial eigenvalues of~$\cH f_b$ are~$f'_b=\sqrt{1+b^2/u^2}$ and~$(uf'_b)'=1/f'_b$. Thus~$\det\widehat h=1$ in these coordinates. On fixed annuli away from zero we have, with all derivatives,
\begin{equation}\label{eq:exp}
f_b(u)=u-\frac{b^2}{2u}+O(b^4)\,.
\end{equation}
Thus the transition is positive for all small~$T$.

In one resolution chart write~$\zeta=z_1^2$, $w=z_2/z_1$, so~$u=|\zeta|(1+|w|^2)$. Near zero, $f_b(u)-b\log u$ is smooth in~$u^2$ with linear coefficient~$1/(4b)$. Removing~$b\log|\zeta|$ from the potential off the curve gives a smooth positive metric across it, with tangential potential~$b\log(1+|w|^2)$ up to a constant. Interchanging the coordinates gives the other chart. In particular,
\begin{equation*}
\int_{E_j}\widehat\omega=b_j\int_{\C}\frac{(\ii/2)\,dw\wedge d\bar w}{(1+|w|^2)^2}
=\pi b_j=t_j\,.
\end{equation*}
Off the curves the difference from the flat form has a global potential. By the relative cohomology sequence and the Thom isomorphism, $[\widehat\omega]-\kappa$ lies in the span of~$[E_j]$. Now~$\kappa\cdot E_j=0$ and~$E_j\cdot E_k=-2\delta_{jk}$ give~\eqref{eq:class}.

The invariant form~$\Omega=dz_1\wedge dz_2$ descends and extends without zeros since~$2\Omega=d\zeta\wedge dw$. Set~$dV_\Omega=\Omega\wedge\bar\Omega/4$. For a K\"ahler form~$\omega$ on~$X$ define
\begin{equation}\label{eq:vol}
\Theta(\omega)=\frac{\omega^2/2}{dV_\Omega}\,.
\end{equation}
This smooth function equals~$\det h$ in flat coordinates. The ratio is independent of coordinates because both volume forms acquire the same Jacobian factor. The Ricci form is~$-\ii\dd\log\Theta(\omega)$, so Ricci-flatness is equivalent to constancy of~$\Theta(\omega)$ on the compact surface.

\paragraph{Estimates on rescaled balls.}
Let~$D_s(y)=sy$, which lifts by~$(\zeta,w)\mapsto(s^2\zeta,w)$. In a core, the metric~$s^{-2}D_s^*\widehat g$ has potential~$f_{b_j/s^2}(|y|^2)$ since~$f_b(s^2u)=s^2f_{b/s^2}(u)$. Write~$Z$ for the minimal resolution of~$\C^2/\{\pm1\}$ and~$\gEH$ for the complete Eguchi--Hanson metric on~$Z$ with parameter one. We use~$D_s$ only where its image lies in the chosen node chart.

\begin{proposition}\label{prop:est}
For all sufficiently small~$T$ the form~$\omega_{\mathbf t}$ of~$g_{\mathbf t}$ can be written as~$\widehat\omega+(\ii/2)\dd\phi$ with a smooth real function~$\phi$ on~$X$ satisfying
\begin{equation}\label{eq:est}
\|\phi\|_{C^0(X)}\leq C\eps\,,\qquad
\|\phi\|_{C^{10}(K)}\leq C_K\eps\quad(K\Subset\reg)\,.
\end{equation}
In each ball, with~$s=\ell_j$ on the resolved region~$|y|\leq2$, or with~$\ell_j\leq s\leq\rho$ on the annulus~$1/2\leq |y|\leq2$,
\begin{equation}\label{eq:scaled}
\|s^{-2}D_s^*(g_{\mathbf t}-\widehat g)\|_{C^8}\leq C\eps\,.
\end{equation}
The norms use fixed smooth charts on~$Z$ and on the quotient annulus, respectively. The constants are independent of the ratios of the~$b_j$.
\end{proposition}

The proof occupies Section~\ref{sec:inverse}. A quadratic term in a potential survives the rescaling~$f\mapsto s^{-2}f\circ D_s$. We will absorb the mixed quadratic terms into the local model. The following lemma identifies the harmonic functions needed for this construction.

\begin{lemma}\label{lem:EH}
Every real harmonic function on~$(Z,\gEH)$ of growth~$O((1+r)^3)$ is of the form
\begin{equation}\label{eq:modes}
a+\Re q(z)+f'_1(u)\,z^*Bz\,,
\end{equation}
where~$a$ is real, $q$ is a homogeneous holomorphic quadratic and~$B$ is a trace-free Hermitian matrix. The star denotes conjugate transpose. The restrictions of these functions to~$r=1$ span exactly the constants and the spherical harmonics of degree two.
\end{lemma}

\begin{proof}
The holomorphic quadratics descend smoothly, as the resolution charts show. For a positive Hermitian matrix~$H$, the potential~$f_b(z^*Hz)$ is obtained by the linear substitution~$H^{1/2}z$ and the metric matrix in flat coordinates has determinant~$\det H$. The difference~$f_b(z^*Hz)-f_b(u)$ is smooth on the resolution. In the first chart~$z^*Hz=|\zeta|\,\eta^*H\eta$ with~$\eta=(1,w)^{\mathsf T}$. Thus the ratio~$z^*Hz/u$ is smooth and positive, and both squared arguments are smooth. This handles the logarithmic and regular terms separately. For~$H=\exp(\tau B)$ the log determinant in flat coordinates is zero. Its derivative at~$\tau=0$ is~$\tfrac14\Delta_{\gEH}(f'_1(u)z^*Bz)$ when~$b=1$. This proves harmonicity of the last term of~\eqref{eq:modes}.

Let~$H_0$ be a harmonic function of the stated growth. Lift its end to the double cover and cut it off to zero near the origin in~$\R^4$, giving an even function~$\widetilde H_0$. On annuli of radius~$R\geq2$ the rescaled metric differs from the flat metric by~$O(R^{-4})$ with all derivatives by~\eqref{eq:exp}. Interior Schauder estimates give~$|\partial^k\widetilde H_0|=O(R^{3-k})$. Consequently~$\Delta_0\widetilde H_0=O((1+r)^{-3})$ for the Euclidean Laplacian.

Convolve~$\Delta_0\widetilde H_0$ with~$-1/(4\pi^2|x|^2)$, the fundamental solution of~$\Delta_0$. The integral is absolutely convergent and is~$O(R^{-1})$ at~$|x|=R$ for large~$R$. In fact the parts with~$|y|<R/2$, $R/2\leq|y|\leq2R$ and~$|y|>2R$ are bounded respectively by constants times
\begin{equation*}
R^{-2}R\,,\qquad R^{-3}\int_{|z|\leq3R}|z|^{-2}\,dz\,,\qquad
\int_{2R}^{\infty}r^{-2}\,dr\,.
\end{equation*}
Testing against compactly supported smooth functions and applying Fubini shows that the convolution solves the Poisson equation distributionally. Subtracting it from~$\widetilde H_0$ leaves an even entire harmonic function of at most cubic growth. Interior derivative estimates on expanding balls make its fourth derivatives zero. It is therefore a constant plus a real harmonic quadratic. The pure and mixed complex terms of the latter are~$\Re q$ and~$z^*Bz$, with the trace condition imposed by harmonicity. Replacing the mixed term by~$f'_1(u)z^*Bz$ changes it by~$O(r^{-2})$ at infinity. The difference between~$H_0$ and the resulting global harmonic function tends to zero, hence vanishes by the maximum principle. Finally~$f'_1(1)=\sqrt2$, so restriction to the unit sphere gives precisely the asserted space.
\end{proof}

\section{Solving the volume equation at independent scales}\label{sec:inverse}

We split off the modes in Lemma~\ref{lem:EH} at each node. This lets the remaining potential decay to third order in the local scale. The use of a variable model and a remainder of weight greater than two is related to the treatment of conical singularities by Hein and Sun~\cite[Theorem~2.14 and proof of Theorem~2.19, (U), (F)]{HS}. Here each cone has been resolved, and we impose the normalization on a sphere in its smooth model.

\paragraph{Norms and unknowns.}
Fix~$\beta=1/2$. For a real function~$v$ on~$X$ define~$\|v\|_{k,\delta}$ as the maximum of its ordinary~$C^{k,\beta}$ norm outside the open node balls of radius~$\rho$ and the supremum of
\begin{equation*}
s^{-\delta}\|v\circ D_s\|_{C^{k,\beta}}
\end{equation*}
over the charts and scales in~\eqref{eq:scaled}. Write~$|v|_\delta$ for the analogous weighted supremum norm without a H\"older seminorm. For fixed~$\mathbf t$ the norm~$\|\cdot\|_{k,\delta}$ is equivalent to the usual~$C^{k,\beta}$ norm. We denote the resulting real Banach space by~$C^{k,\beta}_\delta(X)$.

Choose a base point outside the node balls of radius~$3\rho$. The remainder~$v\in C^{10,\beta}_3(X)$ must vanish at the base point. For each~$j$ we require~$y\mapsto v(D_{\ell_j}y)$ on~$|y|=1$ to be orthogonal in round measure to the constants and the spherical harmonics of degree two. Let~$\xi$ consist of~$v$, a real scalar~$\lambda$, and one triple~$(a_j,q_j,B_j)$ as in~\eqref{eq:modes} for each node. Take
\begin{equation*}
\|\xi\|=\|v\|_{10,3}+|\lambda|+\sum_j(|a_j|+|q_j|+|B_j|)\,,
\end{equation*}
using fixed coefficient norms. With the cutoff at the $j$th node denoted by~$\chi_j$, define
\begin{align}
H_j&=e^{\lambda/2}\exp B_j\,,\notag\\
\phi(\xi)&=v+\sum_j\chi_j\left(a_j+\Re q_j(z)+f_{b_j}(z^*H_jz)-f_{b_j}(u)\right)\,.\label{eq:ansatz}
\end{align}
All local terms in the sum use centered coordinates. The potential is globally defined by the smoothness verified in Lemma~\ref{lem:EH}. The linear conditions on~$v$ define a closed subspace of the product of the function space and the parameter spaces. Our equation on a neighborhood of zero in this subspace is~$\mathcal F(\xi)=0$, where
\begin{equation}\label{eq:operator}
\omega(\xi)=\widehat\omega+\tfrac{\ii}{2}\dd\phi(\xi)\,,\qquad
\mathcal F(\xi)=\log\Theta(\omega(\xi))-\lambda\in C^{8,\beta}_1(X)\,.
\end{equation}
The scalar~$\lambda$ accounts for the constant mode of the Laplacian. Including it in~$H_j$ makes the volume equation exact in each core when~$v=0$.

\begin{lemma}\label{lem:nonlinear}
For all sufficiently small~$T$ there is a ball~$\|\xi\|\leq d$ of radius independent of~$\mathbf t$ on which~$\omega(\xi)$ is positive and the first two derivatives of~$\mathcal F$ are uniformly bounded in the indicated norms. Moreover~$\|\mathcal F(0)\|_{8,1}\leq C\eps$.
\end{lemma}

\begin{proof}
The last assertion follows from~\eqref{eq:exp}, since the error lies on the fixed transition annuli. On the exterior all derivatives used in the map are uniformly controlled for small~$d$. In each core with~$v=0$ the metric is the pullback of the model by~$H_j^{1/2}$. Its volume ratio~$\Theta$ is~$e^\lambda$. Hence~$\mathcal F$ vanishes there identically in the finite-dimensional parameters.

More precisely, after dilation and metric rescaling the model matrix~$G$ has parameter~$b_j/s^2$ in the transformed coordinates. On the annuli this parameter ranges in~$[0,1]$, including the flat limit. On the resolved inner ball it is one. Thus~$G$ is uniformly positive with bounded derivatives in the charts and in the parameters. The added complex Hessian~$D$ of~$s^{-2}v\circ D_s$ has~$C^{8,\beta}$ norm at most~$Cs\|v\|_{10,3}$. In any such chart the expression in~\eqref{eq:operator} is
\begin{equation*}
\log\det(G+D)-\log\det G
=\int_0^1\tr\big((G+\tau D)^{-1}D\big)\,d\tau\,.
\end{equation*}
The identity holds on the exceptional curves as well, since the ratio in~\eqref{eq:vol} cancels the coordinate volume factor. For small~$d$ the inverse is uniformly bounded in~$C^{8,\beta}$. Every term after up to two parameter or function differentiations contains~$D$ or a variation of~$D$, hence gains the factor~$s$ required by the target norm.
\end{proof}

\begin{lemma}\label{lem:linear}
For all sufficiently small~$T$ the map~$\mathcal L=\mathcal F'(0)$ is an isomorphism onto the target space, with
\begin{equation}\label{eq:inverse}
\|\xi\|\leq C\|\mathcal L\xi\|_{8,1}\,.
\end{equation}
\end{lemma}

\begin{proof}
The variation of the potential is
\begin{equation*}
W=v+\sum_j\chi_j\left(a_j+\Re q_j+f'_{b_j}(u)\big(z^*B_jz+\lambda u/2\big)\right)\,.
\end{equation*}
By~\eqref{eq:vol} and the formula for the derivative of the log determinant,
\begin{equation}\label{eq:lin}
\mathcal L\xi=\tr(\widehat h^{-1}\cH W)-\lambda
=\tfrac14\Delta_{\widehat g}W-\lambda\,.
\end{equation}
In the cores the determinant identity in Lemma~\ref{lem:nonlinear} reduces this to~$\mathcal L\xi=\tfrac14\Delta_{\widehat g}v$.

\emph{Solvability for fixed areas.}
For fixed~$\mathbf t$ the map~$\xi\mapsto(W,\lambda)$ is a bijection onto pairs consisting of a real~$C^{10,\beta}$ function vanishing at the base point and a scalar. Indeed, on~$z=\ell_j y$ with~$|y|=1$ the term to subtract from~$W$ to recover~$v$ is
\begin{equation*}
a_j+\ell_j^2\big(\Re q_j(y)+\sqrt2\,y^*B_j y+\lambda/\sqrt2\big)\,.
\end{equation*}
For given~$\lambda$ the spherical projections determine~$a_j,q_j,B_j$ uniquely, by Lemma~\ref{lem:EH}. This yields the inverse correspondence. To solve~$\mathcal L\xi=f$ take~$\lambda$ equal to the negative of the~$\widehat g$-average of~$f$. The Poisson equation~$\Delta_{\widehat g}W=4(f+\lambda)$ on the compact connected surface then has a unique normalized solution, of class~$C^{10,\beta}$ by Schauder regularity.

Recovering the quadratic coefficients requires division by~$\ell_j^2$. We therefore prove the uniform bound independently of the norm of this inverse correspondence.

\emph{Limit off the exceptional set.}
Suppose the bound fails along a sequence~$T\to0$. Choose a sequence, suppressing its index, with~$\|\xi\|=1$ and~$\|\mathcal L\xi\|_{8,1}\to0$. Extract limits of the parameters and local limits in one fewer derivative off the nodes, denoting limits by a subscript~$\infty$. The limit~$W_\infty$ has~$\Delta_0W_\infty=4\lambda_\infty$ and is bounded near the nodes. On the flat torus cover the singularities are removable after subtracting~$\lambda_\infty u/2$ locally. Integration on the torus gives~$\lambda_\infty=0$ and then~$W_\infty=0$ by the normalization. In each core the limiting expression for~$W$ is consequently
\begin{equation*}
0=a_{j,\infty}+\Re q_{j,\infty}+z^*B_{j,\infty}z+O(r^3)\,.
\end{equation*}
Taking the constant and quadratic terms proves that all the parameters tend to zero. Thus~$v$ tends to zero on regular compact sets.

\emph{The weighted supremum.}
We claim~$|v|_3\to0$. Otherwise there are points approaching one node with~$|v|\geq c\max(r,\ell_j)^3$ there. This follows directly from the definition on the annuli and the inner ball. Pass to a subsequence. At any scale~$s$ within the core put~$v_s=s^{-3}(v\circ D_s)$ and~$\widehat g_s=s^{-2}D_s^*\widehat g$. The equation becomes
\begin{equation}\label{eq:scaledL}
\tfrac14\Delta_{\widehat g_s}v_s=s^{-1}(\mathcal L\xi)\circ D_s\,.
\end{equation}
The factor~$s^{-1}$ comes from multiplying the Laplacian by~$s^2$ and the function by~$s^{-3}$.

If~$r/\ell_j$ stays bounded, set~$s=\ell_j$. The selected points remain in a fixed compact subset of~$Z$, where~$|v_s|\geq c$ at those points. On every fixed compact set the weighted norms bound~$v_s$ in~$C^{10,\beta}$ and make the right side of~\eqref{eq:scaledL} tend to zero. These bounds follow by using the inner chart and finitely many annuli at scales comparable to~$s$ on that set. Diagonal extraction gives a nonzero harmonic function on~$(Z,\gEH)$, bounded by~$C(1+|y|)^3$ by the weight. Multiplication by~$\ell_j^{-3}$ preserves the zero projections at~$|y|=1$. This contradicts Lemma~\ref{lem:EH}.

If~$r/\ell_j\to\infty$, take~$s=r$ at the chosen points, which now scale to~$|y|=1$. The model converges to the Euclidean metric on compact annuli. The same rescaling gives a nonzero even harmonic limit on~$\R^4\setminus\{0\}$ bounded by~$C|y|^3$ at every radius. It extends through zero and is a polynomial of degree at most three. Evenness and the third-order bound at zero force it to vanish.

\emph{Higher derivatives.}
Interior Schauder estimates give
\begin{equation*}
\|v\|_{10,3}\leq C\left(|v|_3+\|\mathcal L\xi\|_{8,1}
+|\lambda|+\sum_j(|a_j|+|q_j|+|B_j|)\right).
\end{equation*}
For~$s\leq\rho/2$ use~\eqref{eq:scaledL} on the enlarged annulus~$1/4<|y|<3$. The coefficients there are uniformly elliptic with bounded derivatives since~$b_j/s^2\leq1$. For the resolved inner ball use~$|y|<3$ in the parameter-one model. The enlarged sets are covered by a bounded number of charts at comparable scales, including inner charts when~$s$ is comparable to~$\ell_j$. This bounds the local supremum of~$v_s$ by~$C|v|_3$ and the local~$C^{8,\beta}$ norm of the source by~$C\|\mathcal L\xi\|_{8,1}$. The remaining annuli and the exterior lie in~$r\geq\rho/4$. There we apply the unscaled estimates on fixed charts to~\eqref{eq:lin}, moving the cutoff terms to the right. All their coefficients are uniformly bounded. This proves the estimate and contradicts~$\|\xi\|=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:est}]
Lemmas~\ref{lem:nonlinear} and~\ref{lem:linear} imply that~$\xi\mapsto\xi-\mathcal L^{-1}\mathcal F(\xi)$ maps a ball of radius~$C_0\eps$ into itself and is a contraction for fixed sufficiently large~$C_0$ and then small~$T$. Its value at zero is~$O(\eps)$ and its derivative on the ball is~$O(C_0\eps)$. For each fixed~$\mathbf t$ the resulting positive metric is smooth by differentiating the equation in local charts and applying Schauder estimates to the resulting elliptic equations. Its volume ratio is constant, hence the metric is Ricci-flat. Uniqueness identifies it with~$g_{\mathbf t}$. As a check on the scalar, integration gives
\begin{equation}\label{eq:volumecheck}
e^\lambda=\frac{\alpha_{\mathbf t}^2}{\kappa^2}
=1-\frac{\sum_j t_j^2}{2\kappa^2}\,,\qquad
\kappa^2=2\int_XdV_\Omega=\operatorname{Vol}(A,\omega_0)\,.
\end{equation}
The last identity uses the degree-two quotient and the normalization in~\eqref{eq:vol}.

For the solution~$\phi=\phi(\xi)$, the bound~$\|\xi\|\leq C_0\eps$ gives~\eqref{eq:scaled} by the rescaled matrix estimates above. In~\eqref{eq:ansatz}, the variation of~$f_b(z^*Hz)$ with respect to~$H$ is bounded by~$C(u+b)$ for~$H$ near the identity, by the formula for~$f'_b$. This gives the global supremum bound. On fixed regular compact sets all the required derivatives are bounded by the same argument away from~$u=0$, proving~\eqref{eq:est}.
\end{proof}

\section{The first curvature term on straight lines}\label{sec:limit}

Let~$\Lambda=\frac12\Gamma$ be the set of lifts of the sixteen nodes, and let~$j(p)$ be the index of the node below~$p\in\Lambda$. We use the Levi-Civita connection and the conventions
\begin{equation*}
R(U,V)=[\nabla_U,\nabla_V]-\nabla_{[U,V]}\,,\qquad
\Rm(U,V,W,Z)=g(R(U,V)W,Z)\,.
\end{equation*}
Let~$I$ denote the complex structure. For a real Euclidean unit vector~$v$, choose unitary coordinates with~$\partial_1=(v-\ii Iv)/2$ and put~$\dv=\partial_1^2\partial_{\bar1}^2$. With~$h$ the matrix of~$\omega_{\mathbf t}$ as in Section~\ref{sec:models} and~$(h^{\bar k j})=h^{-1}$, define
\begin{equation}\label{eq:R}
\mathcal R_{\mathbf t}(v)=2g_{\mathbf t}\big(R(\partial_1,\partial_{\bar1})\partial_1,\partial_{\bar1}\big)
=-\partial_1\partial_{\bar1}h_{1\bar1}
+\sum_{j,k}h^{\bar k j}\partial_1h_{1\bar k}\,\partial_{\bar1}h_{j\bar1}\,.
\end{equation}
In real notation~$\mathcal R_{\mathbf t}(v)=\tfrac12\Rm(g_{\mathbf t})(Iv,v,v,Iv)$, without normalizing~$v$ in~$g_{\mathbf t}$. The coordinate formula follows by differentiating~$\Gamma^j_{11}=\sum_k h^{\bar k j}\partial_1h_{1\bar k}$ in the~$\bar z_1$ direction.

\begin{proposition}\label{prop:limit}
Every sequence with~$T\to0$ has a subsequence along which the weights~$b_j^2/\eps$ converge to numbers~$\mu_j\in[0,1]$ with~$\max_j\mu_j=1$, and~$\eps^{-1}\Rm(g_{\mathbf t})$ converges locally uniformly on~$\C^2\setminus\Lambda$. Along this subsequence, for every Euclidean unit vector~$v$,
\begin{equation}\label{eq:limit}
\lim\eps^{-1}\mathcal R_{\mathbf t}(v)=\tfrac12 S_v(x)\,,\qquad
S_v(x)=\sum_{p\in\Lambda}\mu_{j(p)}\,\dv|x-p|^{-2}\,.
\end{equation}
The restriction of~$S_v$ to every nontrivial regular line segment parallel to~$v$ is nonconstant.
\end{proposition}

\begin{proof}
\emph{The periodic potential.}
Pass to a subsequence so that the sixteen limits~$\mu_j$ exist. They lie in~$[0,1]$ and their maximum is one. Put~$u_p=|x-p|^2$ and lift~$\phi$ from Proposition~\ref{prop:est}. Then~$h=\mathrm{Id}+\eps\,\cH U_{\mathbf t}$, where
\begin{equation*}
U_{\mathbf t}(x)=\eps^{-1}\left(\phi(x)+\sum_{p\in\Lambda}\chi(|x-p|)
\big(f_{b_{j(p)}}(u_p)-u_p\big)\right).
\end{equation*}
At most one summand is active. By~\eqref{eq:est} and~\eqref{eq:exp} we can extract a further subsequence converging in~$C^8$ on regular compact sets to a~$\Gamma$-periodic function~$U$. For each fixed~$x$ near~$p$ with~$x\neq p$, the scaled model term tends to~$-\mu_{j(p)}/(2u_p)$. The bound for~$\phi/\eps$ is uniform in~$x$, so
\begin{equation}\label{eq:sing}
U(x)=-\frac{\mu_{j(p)}}{2|x-p|^2}+O(1)\qquad(x\to p)\,.
\end{equation}
On regular compact sets we have~$\det h=1+(\eps/4)\Delta_0 U+o(\eps)$. Comparing with~\eqref{eq:volumecheck} gives
\begin{equation*}
\Delta_0 U=d_0\,,\qquad d_0=-\frac{2\pi^2}{\kappa^2}\sum_{j=1}^{16}\mu_j\,.
\end{equation*}
Since~$\Delta_0 u_p=8$, the function~$U+\mu_{j(p)}/(2u_p)-d_0 u_p/8$ is bounded and harmonic near~$p$ off the node. It therefore extends harmonically through~$p$.

\emph{Recovering the fourth derivatives.}
For every real coordinate derivative~$\partial^\nu$ of order three consider
\begin{equation*}
\partial^\nu U(x)+\frac12\sum_{p\in\Lambda}\mu_{j(p)}\,\partial^\nu |x-p|^{-2}\,.
\end{equation*}
The derivatives of order~$k\geq0$ of the summands are~$O(|p|^{-5-k})$ on fixed compact sets for large~$|p|$. This is summable in dimension four. The preceding local formula cancels the singularity at each node, and the third derivative kills the quadratic term. Absolute convergence allows reindexing under translations by~$\Gamma$, so the expression extends to a harmonic function on the flat torus. It is constant. Differentiating once more and taking complex linear combinations gives~$-\dv U=S_v/2$. Starting with third derivatives removes any additive constant from the fourth-derivative identity.

In~\eqref{eq:R} the quadratic term is~$O(\eps^2)$ on regular compact sets and the linear term is~$-\eps\,\dv U_{\mathbf t}$. This proves~\eqref{eq:limit}. The same expansion gives convergence of all rescaled curvature components. The subsequence chosen for the potentials works for every~$v$.

\emph{Complexifying the line parameter.}
Fix a regular point~$x$. In the coordinates adapted to~$v$ write~$p-x=(d_p+\ii c_p,w_p)$ with real~$d_p,c_p$. Put
\begin{equation*}
B_p=|w_p|^2\,,\qquad r_p=\sqrt{c_p^2+B_p}\,,\qquad Q_p(s)=(s-d_p)^2+r_p^2\,.
\end{equation*}
Differentiate the kernel in the ambient coordinates, then restrict to~$x+sv$. Two holomorphic derivatives of~$|z-p|^{-2}$ give~$2(\bar z_1-\bar p_1)^2|z-p|^{-6}$. Applying two antiholomorphic derivatives and using~$|z_1-p_1|^2=Q_p-B_p$ on the real line gives
\begin{equation}\label{eq:kernel}
(\dv|\cdot-p|^{-2})(x+sv)=\frac4{Q_p^3}-\frac{24B_p}{Q_p^4}+\frac{24B_p^2}{Q_p^5}\,.
\end{equation}
Continue the right-hand side in~$s\in\C$. Both roots of~$Q_p$ have modulus~$|p-x|$. Thus the possible poles are locally finite. For~$|s|\leq R$ and~$|p-x|>2R$, factorization gives~$|Q_p(s)|\geq(|p-x|-R)^2$. Since~$B_p\leq|p-x|^2$, the tail is normally convergent by comparison with~$\sum |p-x|^{-6}$. This defines a meromorphic continuation~$\widetilde S_{x,v}(s)$ of~$s\mapsto S_v(x+sv)$.

Since~$\Gamma$ spans~$\R^4$, a coset of weight one cannot lie in the affine complex line~$x+\C v$. Choose a point~$p$ in it with~$w_p\ne0$. At~$s_*=d_p+\ii r_p$ with~$r_p>0$, every monic real quadratic sharing that root equals~$Q_p$. Only finitely many terms share it, and all other terms together are holomorphic nearby. Hence
\begin{equation}\label{eq:cluster}
\lim_{s\to s_*}Q_p(s)^5\widetilde S_{x,v}(s)
=24\sum_{\substack{q\in\Lambda\\Q_q=Q_p}}\mu_{j(q)}|w_q|^4\geq24|w_p|^4>0\,.
\end{equation}
The identity theorem excludes constancy on any regular interval.
\end{proof}

In the equal-area square case this recovers the first regular metric correction of Fu, Liu, Xiao and Yau~\cite[(1.1), (2.19), Theorem~5.6]{Fu}. Their scale is~$a^2=b_j$ and their coefficient of~$a^4$ is~$\ii\dd H_{\rm G}$. The singular term of~$H_{\rm G}$ is~$-1/(4u_p)$, with constant Laplacian off the nodes. Thus~$U/2-H_{\rm G}$ extends smoothly with constant Laplacian on the torus and is constant by integration and harmonicity. Formula~\eqref{eq:cluster} also works when only one node retains positive weight.

\section{Negative variations on long segments}\label{sec:index}

Along a geodesic with velocity~$V=\dot\gamma$ let~$\cJ_V W=R(W,V)V$ on~$V^\perp$. The operator~$\cJ_V$ is self-adjoint by the curvature symmetries and has trace~$\Ric(V,V)=0$. For orthonormal~$V,E$ put~$\secs(V,E)=\langle\cJ_V E,E\rangle$. On normal fields the index form is
\begin{equation}\label{eq:form}
\mathcal I(W,W)=\int\big(|\nabla_VW|^2-\langle\cJ_V W,W\rangle\big)\,ds\,.
\end{equation}
The tangential and normal parts are orthogonal for~$\mathcal I$, since the splitting is parallel and~$R(V,V)=0$. The tangential form on a field~$fV$ is~$|V|^2\int|f'|^2\,ds$, so the normal fields determine the index. Formula~\eqref{eq:form} holds at any constant speed~$a>0$, with~$\cJ_V=a^2\cJ_{V/a}$. Changing to arclength multiplies the form by~$1/a$ and preserves its index.

\paragraph{Curvature in a given direction.}
The complex structure~$I$ belongs to a parallel quaternionic triple~$I,J,K$ for~$g_{\mathbf t}$. Indeed~$\Omega$ has constant norm and is parallel for the induced Chern connection. By~\eqref{eq:vol} and~\eqref{eq:volumecheck}, at any point there is a complex coframe~$\theta_1,\theta_2$ with
\begin{equation*}
g_{\mathbf t}=|\theta_1|^2+|\theta_2|^2\,,\qquad
e^{\lambda/2}\Omega=\theta_1\wedge\theta_2\,.
\end{equation*}
In this coframe the real and imaginary parts of~$e^{\lambda/2}\Omega$ define~$J$ and~$K$ by pairing with the metric. For example, $g_{\mathbf t}(J\cdot,\cdot)=\Re(e^{\lambda/2}\Omega)$. These endomorphisms satisfy~$I^2=J^2=K^2=IJK=-1$. The same argument holds on~$\gEH$. In particular~$IV,JV,KV$ form a parallel normal frame along a unit-speed geodesic, periodic whenever the geodesic is closed.

For every nonzero~$V$ we will use the pointwise implication
\begin{equation}\label{eq:jac}
\cJ_V=0\quad\Longrightarrow\quad \Rm=0\,.
\end{equation}
Every curvature endomorphism commutes with the triple. If~$\cJ_V=0$, each~$R(W,V)$ kills~$V$, hence the entire quaternionic frame. For arbitrary vectors the pair symmetry gives
\begin{equation*}
\langle R(U,W)V,Z\rangle=\langle R(V,Z)U,W\rangle=0\,.
\end{equation*}
Thus~$R(U,W)$ kills~$V$ as well, and the frame argument applies again. This also works for a limit of curvature tensors divided by positive scalars when the metric and the triple converge at the point. A subsequence of orthogonal triples always converges in a converging orthonormal frame.

\begin{lemma}\label{lem:arc}
There exist~$h_*,a>0$ such that, for all small~$T$, every unit-speed segment of length one contains an interval of length~$h_*\sigma$ carrying a parallel unit normal~$E$ with
\begin{equation}\label{eq:arc}
\secs(V,E)\geq a\,d/\sigma^2\,,
\qquad
(\sigma,d)=(1,\eps)\quad\text{or}\quad(\ell_j,1)
\end{equation}
for some~$j$ in the second case.
\end{lemma}

\begin{proof}
Choose~$0<\delta<\rho$ with~$\delta^2<1/32$. On each annulus~$M\ell_j\leq r\leq\delta$ we have
\begin{equation*}
\Hess_{g_{\mathbf t}}r^2\geq g_{\mathbf t}
\end{equation*}
for fixed sufficiently large~$M$ and small~$T$. In fact, scaling at~$s=r$ gives a model of parameter at most~$M^{-2}$ and a~$C^1$ error~$O(\eps)$ by~\eqref{eq:scaled}. At unit radius the Euclidean Hessian is twice the metric. The inequality scales back unchanged.

The middle half of the segment therefore meets either the fixed exterior~$r\geq\delta$ of the node balls or an inner region~$r\leq M\ell_j$. Otherwise this half lies in one intermediate annulus. There~$(r^2)''\geq1$ would give a midpoint value at most~$\delta^2-1/32<0$.

Suppose the assertion is false. For each sufficiently large~$n$ there would be a metric with~$T_n<1/n$ and a segment having no admissible interval for~$h_*=a=1/n$. Choose a meeting time~$s_n\in[1/4,3/4]$ as above. Pass to a subsequence with the same alternative and center time at~$s_n$. In the exterior, lift a ball about the limit point to the flat cover. The initial data converge after extraction, and the geodesics converge on some fixed time interval about zero to a regular straight segment of unit direction~$v$. This follows from~$C^2$ convergence of the metrics there and continuous dependence for the geodesic equation. Parallel transport converges on the same interval.

By Proposition~\ref{prop:limit}, at some interior time the limit of~$\eps^{-1}\Rm$ is nonzero. By~\eqref{eq:jac} the limiting Jacobi operator in the velocity direction is nonzero. Being trace-free it has a positive eigenvalue. Parallel translation of a corresponding unit vector gives a positive lower bound for the limit of~$\eps^{-1}\secs(V,E)$ on a smaller interval. Project that vector to the varying normal spaces at the chosen time, normalize and parallel translate. Uniform convergence on a smaller closed interval then gives half the positive lower bound for all sufficiently large~$n$. This contradicts the choice of the sequence since the interval has fixed positive length.

In the other case fix the node~$j$ by taking a subsequence. Use time~$\tau=(s-s_n)/\ell_j$ and the metric~$\ell_j^{-2}D_{\ell_j}^*g_{\mathbf t}$, so that the rescaled curves have unit speed. The metrics converge on compact subsets of~$Z$ to~$\gEH$ by~\eqref{eq:scaled}, using the annuli for scaled radii larger than two. The centered points lie in the compact region~$|y|\leq M$, and~$\gEH$ has nowhere vanishing curvature~\cite[(2.4)]{Lye}. The same eigenvalue argument gives a positive lower bound on an interval of fixed rescaled length. Returning to the original metric multiplies lengths by~$\ell_j$ and sectional curvatures by~$\ell_j^{-2}$. This gives the second alternative of~\eqref{eq:arc}, again a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounds}]
\emph{Fixed endpoints.}
On a block of length~$3N$, with~$N$ a positive integer, take a parallel orthonormal normal frame~$e_i$, $1\leq i\leq3$. Let~$\eta$ rise linearly from zero to one in the first third, stay one in the middle third and fall linearly to zero in the last third. Trace-freeness gives
\begin{equation*}
\sum_{i=1}^3\mathcal I(\eta e_i,\eta e_i)=3\int|\eta'|^2\,ds=\frac6N\,.
\end{equation*}
Divide the middle third into~$N$ unit intervals. In each, choose the subinterval from Lemma~\ref{lem:arc} and denote its left endpoint by~$s_0$. Write~$E=\sum_i a_i e_i$ there. The coefficients are constant and~$\sum_i a_i^2=1$. Fix a nonnegative nonzero~$\psi_0\in C^\infty_c((0,h_*))$ and put~$\psi(s)=\psi_0((s-s_0)/\sigma)$. On this subinterval add~$\theta\psi a_i E$ to the $i$th field, with~$\theta>0$. Since~$\eta=1$ there, all mixed derivative terms vanish. The change in the sum of the three forms is
\begin{equation}\label{eq:gain}
\theta^2\int|\psi'|^2\,ds-\int (2\theta\psi+\theta^2\psi^2)\secs(V,E)\,ds
\leq \sigma^{-1}(C_2\theta^2-c_2\theta d)\,.
\end{equation}
Here~$C_2=\int|\psi_0'|^2$ and~$c_2=2a\int\psi_0$ are positive. With~$\theta=c_2d/(2C_2)$ the sum decreases by at least~$c_3d^2/\sigma\geq c_3\eps^2$ per interval for small~$T$. The subintervals have disjoint interiors. The resulting sum is at most~$6/N-c_3N\eps^2$, which is negative for~$N=\lceil B/\eps\rceil$ with~$c_3B^2>6$. Some field in the block has negative index form. Extension by zero from each full block gives~$H^1$ fields with pairwise vanishing cross terms. Taking one negative direction per block gives a negative definite subspace of dimension~$\lfloor L/(3N)\rfloor$. Since~$3N\leq C/\eps$, this proves~\eqref{eq:dir}.

\emph{Periodic lower bound.}
The Dirichlet fields on a period are admissible periodic fields. Suppose the periodic index were zero. As in the argument of Bourguignon and Yau~\cite[Theorem~1.7]{Lye}, the three periodic parallel normals satisfy
\begin{equation*}
\sum_{S\in\{I,J,K\}}\mathcal I(SV,SV)=-\int_0^L\Ric(V,V)\,ds=0\,.
\end{equation*}
Nonnegativity makes each summand zero. Polarization then gives~$\mathcal I(SV,W)=0$ for every periodic normal field~$W$. In particular, taking~$W=\cJ_V(SV)$ in the bilinear version of~\eqref{eq:form} gives~$-\int_0^L|W|^2\,ds=0$. Hence~$\cJ_V=0$ along the entire closed geodesic. Applying Lemma~\ref{lem:arc} to a unit interval of its periodic extension gives a contradiction, even when~$L<1$. Combining this with~$\max(1,\lfloor x\rfloor)\geq x/2$ proves the lower bound after decreasing~$c$.

\emph{Periodic upper bound.}
At each point there is a chart at scale~$s\geq c_4\sqrt m$ in which the rescaled metric is uniformly elliptic with bounded~$C^2$ norm on a coordinate ball of uniform radius centered there. Indeed, use fixed exterior charts, a finite atlas on the inner model, or annular charts at the radius of the point, with~\eqref{eq:scaled}. In particular~$|\Rm|\leq C/m$. On a smaller uniform coordinate ball the squared coordinate distance to the center has positive Hessian, since its Christoffel term vanishes at the center and is bounded by a constant times the radius. A nonconstant closed geodesic through the center must leave this ball, since the squared coordinate distance would otherwise be strictly convex along a periodic curve. Uniform ellipticity gives a lower bound~$c s$ for the length needed to reach its boundary. Thus~$L\geq c_5\sqrt m$.

Divide the period into~$q=\lceil L/(\delta_1\sqrt m)\rceil$ equal pieces. Imposing zero normal values at all division points has codimension at most~$3q$. On each piece the Dirichlet Poincar\'e inequality in a parallel frame gives
\begin{equation*}
\int|W|^2\,ds\leq\frac{\delta_1^2m}{\pi^2}\int|\nabla_VW|^2\,ds\,.
\end{equation*}
Since~$|\Rm|\leq C/m$, the form is nonnegative on this subspace for a fixed sufficiently small~$\delta_1>0$. Hence~$\ind_{\rm per}\leq3q$. The length lower bound absorbs the rounding error and proves~\eqref{eq:per}.
\end{proof}

\section{Sharpness on the square Kummer surface}\label{sec:sharp}

Take~$\Gamma=(\Z+\ii\Z)^2$ and~$t_j=t$ for all~$j$, so~$\eps=(t/\pi)^2$. We realize the two index scales in~\eqref{eq:per} on different totally geodesic surfaces in the same metric. On the torus the key estimate controls the integral of the curvature against the test fields in the index form over arbitrarily long periods.

\paragraph{The torus and its normal curvatures.}
Use the order-four symmetry and torus of Lye~\cite[Notation~5.3 and Theorem~5.4]{Lye},
\begin{equation*}
F(z,w)=(z,\ii w+1/2)\,,\qquad M=\{[z,w_0]:z\in\C/(\Z+\ii\Z)\}\,,\qquad
w_0=(1+\ii)/4\,.
\end{equation*}
The map commutes with the sign involution modulo the lattice, lifts holomorphically and preserves the class since the areas are equal. It is an isometry by uniqueness. As~$w_0\ne-w_0$ modulo the lattice, $M$ is embedded and misses the nodes. It is a component of the fixed set, hence totally geodesic. Identify~$M$ with~$\R^2/\Z^2$ by the coordinate~$z$. Its induced metric has the form
\begin{equation}\label{eq:torus}
g_M=(1+\eps h_t)|dz|^2\,,\qquad \|h_t\|_{C^8}\leq C
\end{equation}
by Hermitian symmetry,~\eqref{eq:exp} and~\eqref{eq:est}.

Along a geodesic in~$M$ with unit tangent~$U$, take the parallel frame~$IU,JU,KU$ normal to the geodesic. The last two vectors span the normal plane of~$M$. The differential~$dF$ fixes~$TM$ and acts by a quarter-turn on its orthogonal complement, since the complex eigenspaces for~$1$ and~$\ii$ are orthogonal. The Jacobi operator commutes with~$dF$ because~$dF$ fixes~$U$. It therefore preserves~$\R IU$ and the normal plane of~$M$. Its symmetric restriction to that plane is scalar. The Gauss equation and zero Ricci curvature give
\begin{equation}\label{eq:diag}
\cJ_U=K_M Q\,,\qquad Q=\operatorname{diag}(1,-1/2,-1/2)
\end{equation}
in this frame, with~$K_M$ the Gaussian curvature.

\paragraph{Controlling the drift of a minimizing geodesic.}
Use the flat metric for norms, gradients and integration on the coordinate torus unless indicated otherwise. Put~$v=(1,\sqrt2)/\sqrt3$. For any smooth real function~$f$ on the flat two-torus let~$\bar f$ denote its flat mean. There exists a periodic function~$F_f$ such that
\begin{equation}\label{eq:cohom}
v\cdot\nabla F_f=f-\bar f\,,\qquad
\|F_f\|_{C^1}\leq C\|f\|_{C^6}\,.
\end{equation}
Indeed~$|n\cdot v|\geq c/|n|$ for~$0\ne n\in\Z^2$ by~$|n_1^2-2n_2^2|\geq1$. Set the constant Fourier coefficient of~$F_f$ to zero and divide the coefficient of~$f$ at each~$n\neq0$ by~$2\pi\ii n\cdot v$. Since that coefficient of~$f$ is bounded by~$C\|f\|_{C^6}|n|^{-6}$, the differentiated series is absolutely summable by comparison with~$\sum_{n\ne0}|n|^{-4}$.

Choose a primitive vector~$p\in\Z^2$ with~$P=|p|\geq\eps^{-1}$ and~$|p/P-v|\leq\eps$. There are arbitrarily large such~$P$ by taking reduced rational approximations to~$\sqrt2$. Minimize the energy in~$M$ among curves of period~$P$ and winding~$p$. On the cover write a minimizer as~$x(s)$, with~$x(P)=x(0)+p$. Existence follows by taking initial points in a compact fundamental domain and using weak~$H^1$ compactness, uniform convergence and lower semicontinuity of the energy. The Euler--Lagrange equation with periodic variations gives a smooth geodesic with periodic velocity and constant metric speed~$a$. Uniform comparability in~\eqref{eq:torus}, the displacement and comparison with the line of velocity~$p/P$ give~$c\leq a\leq C$. Its length is~$L=aP$. Total geodesy makes it a geodesic of~$X$. If it were a multiple cover in~$X$, a shorter period would also close up in the embedded torus~$M$, contrary to primitivity of~$p$.

Write~$y=x'-v$ and~$D^2=\int_0^P |y|^2\,ds$. We claim
\begin{equation}\label{eq:drift}
D^2\leq C\eps^2P\,.
\end{equation}
Indeed, every competitor with this displacement satisfies
\begin{equation*}
\int_0^P|x'|^2\,ds=P+2v\cdot(p-Pv)+D^2\,,
\end{equation*}
where~$D$ is computed for that competitor. The first two terms are the same for all competitors. For the metric perturbation, integrate~\eqref{eq:cohom} along the curve. As~$F_{h_t}(x(P))=F_{h_t}(x(0))$,
\begin{equation*}
\int_0^P(h_t(x)-\bar h_t)\,ds=-\int_0^P\nabla F_{h_t}(x)\cdot y\,ds\,.
\end{equation*}
Since~$\big||x'|^2-1\big|\leq 2|y|+|y|^2$, the difference between~$\int_0^P h_t(x)|x'|^2\,ds$ and~$P\bar h_t$ is at most~$C(\sqrt P D+D^2)$ by Cauchy--Schwarz. For the straight competitor~$D\leq\eps\sqrt P$. Comparing energies after canceling the common terms yields
\begin{equation*}
D^2\leq \eps^2P+C\eps(\sqrt P D+D^2+\eps P)\,.
\end{equation*}
Absorption and Young's inequality prove~\eqref{eq:drift}.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}, part~1]
Let~$k=K_M/\eps$ and denote the two-dimensional flat Laplacian by~$\Delta_{\rm fl}$. The conformal curvature formula gives
\begin{equation*}
K_M=-\frac{\Delta_{\rm fl}\log(1+\eps h_t)}{2(1+\eps h_t)}\,,\qquad
\|k\|_{C^6}\leq C\,,\qquad \int_M k(1+\eps h_t)\,dx=0\,.
\end{equation*}
In particular~$|\bar k|=\eps\big|\int_M k h_t\,dx\big|\leq C\eps$. Applying~\eqref{eq:cohom} to~$k$ yields along the minimizing curve
\begin{equation*}
K_M(x(s))=\eps\frac{d}{ds}F_k(x(s))+\eps\big(\bar k-\nabla F_k(x(s))\cdot y(s)\big)\,.
\end{equation*}
The second term has~$L^1$ norm at most~$C\eps^2P$ since~$\int_0^P|y|\,ds\leq\sqrt P D$ by Cauchy--Schwarz and~$D\leq C\eps\sqrt P$ by~\eqref{eq:drift}. The first has a periodic primitive bounded by~$C\eps$.

Represent a normal field by its coefficient vector~$\mathbf z$ in the periodic parallel frame of~\eqref{eq:diag}. The curvature term in the period~$P$ parameter is~$-a^2\int_0^P K_M\langle Q\mathbf z,\mathbf z\rangle\,ds$. For periodic fields, integration by parts gives
\begin{equation*}
-a^2\eps\int_0^P\frac{d}{ds}F_k(x(s))\langle Q\mathbf z,\mathbf z\rangle\,ds
=2a^2\eps\int_0^P F_k(x(s))\langle Q\mathbf z,\mathbf z'\rangle\,ds\,.
\end{equation*}
The right side is bounded in absolute value by~$\tfrac12\int|\mathbf z'|^2\,ds+C\eps^2\int|\mathbf z|^2\,ds$. Bounding the other curvature term pointwise and using~\eqref{eq:drift} gives
\begin{equation}\label{eq:weight}
\mathcal I(\mathbf z,\mathbf z)\geq\tfrac12\int_0^P|\mathbf z'|^2\,ds-\int_0^P W|\mathbf z|^2\,ds\,,
\qquad W=C(\eps^2+\eps|y|)\,,\qquad \int_0^P W\,ds\leq C'\eps^2 P\,.
\end{equation}
The index form inequality also holds on subintervals for fields vanishing at their endpoints. The bound on the integral of~$W$ is for the full period.

Partition the period into intervals of mass at most~$1/4$ for the measure~$(\eps+W/\eps)\,ds$, taking full mass~$1/4$ except possibly on the last. There are at most~$1+C\eps P\leq C'\eps P$ intervals. On each such interval~$B$, a field vanishing at its endpoints satisfies
\begin{equation*}
\int_B W|\mathbf z|^2\leq |B|\left(\int_B W\right)\int_B|\mathbf z'|^2
\leq \frac1{16}\int_B|\mathbf z'|^2\,.
\end{equation*}
Indeed~$\sup_B |\mathbf z|^2\leq |B|\int_B|\mathbf z'|^2$ and the mass bound gives~$|B|\leq 1/(4\eps)$ and~$\int_B W\leq \eps/4$. Imposing zero values at the partition points thus makes the periodic form nonnegative at a cost of at most three linear constraints per interval. This proves~$\ind_{\rm per}\leq C\eps L$. The longest interval~$B$ has parameter length at least~$c/\eps$, hence metric length at least~$c'/\eps$. On that interval the Dirichlet form dominates~$(7/16)\int_B|\mathbf z'|^2$ on normal fields. It is also positive definite on tangential fields. Reparametrizing by arclength preserves positivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}, part~2]
Multiplication by~$\ii$ in both coordinates preserves the class and induces an isometry. Near the exceptional curve~$E$ over zero it acts by~$(\zeta,w)\mapsto(-\zeta,w)$ in the resolution chart of Section~\ref{sec:models}. Thus~$E$ is totally geodesic. Complex conjugation also induces an isometry. Indeed it is antiholomorphic, pulls the flat form to its negative and reverses the complex orientations of the exceptional curves while permuting them. The negative of its pullback on K\"ahler forms preserves~\eqref{eq:class}, so uniqueness applies. The fixed circle~$\R\mathbb P^1$ of its restriction to~$E$ is totally geodesic in~$E$ and hence is a closed geodesic in~$X$.

By~\eqref{eq:scaled} the induced metric on~$E$, divided by~$t/\pi$, converges in~$C^2$ to the positive-curvature metric with potential~$\log(1+|w|^2)$. Thus the Gaussian curvature of~$E$ is at least~$c/t$, and by total geodesy this is the ambient sectional curvature of~$TE$. For a unit-speed iterate of length~$L$ and velocity~$V$, the periodic parallel field~$IV$ lies in~$TE$. Consequently
\begin{equation*}
\mathcal I(fIV,fIV)\leq\int_0^L\big(|f'|^2-(c/t)f^2\big)\,ds\,.
\end{equation*}
Set~$x=L\sqrt{c/t}/(2\pi)$. The constant function and the sine and cosine modes of frequencies~$2\pi n/L$ with~$1\leq n<x$ span a negative definite space of real dimension~$2\lceil x\rceil-1\geq x$. This proves the claimed lower bound for every iterate.
\end{proof}

\newpage
\begin{proof}[Proof of Corollary~\ref{cor:conj}]
Let~$i(a,b)$ be the Dirichlet index on~$[a,b]$. Extending fields by zero on adjacent intervals gives
\begin{equation*}
i(0,a+L)-i(0,a)\geq i(a,a+L)\geq\lfloor cT^2L\rfloor\,.
\end{equation*}
By the Morse index theorem~\cite[Theorem~15.1]{Milnor}, $i(0,b)$ counts the conjugate times to zero strictly inside~$(0,b)$ with their multiplicities. The difference on the left therefore includes a possible contribution at~$a$ and excludes one at~$a+L$. The index is the same on piecewise smooth and~$H^1$ fields by density, since strict negativity on the unit sphere of a finite-dimensional subspace persists under small perturbations of a basis.

In the square family,~\eqref{eq:dir} gives positive index on every initial segment of length~$C t^{-2}$ for a sufficiently large fixed~$C$. Thus~$\tau(u)\leq C t^{-2}$ for every~$u$. Conversely, start at the left endpoint of the positive definite segment in Theorem~\ref{thm:sharp}. A Jacobi field vanishing there and again anywhere on the segment would give a nonzero field of zero index form by integration by parts and extension by zero. This proves the lower bound for the supremum.

The curvature bound~$|\Rm|\leq C/t$ and the Dirichlet Poincar\'e inequality give positive definiteness on all segments shorter than~$c\sqrt t$, hence~$\tau(u)\geq c\sqrt t$. On the real circle in~$E$ take~$f(s)=\sin(\pi s/L)$ on a segment of length~$L=B\sqrt t$. The upper bound for~$\mathcal I(fIV,fIV)$ now has coefficient~$\pi^2/L^2-c/t$ in front of~$\int f^2\,ds$. This is negative for large fixed~$B$, so a conjugate time occurs before~$B\sqrt t$. This proves the upper bound for the infimum.
\end{proof}

\section*{Use of AI}
\addcontentsline{toc}{section}{Use of AI}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\begingroup
\small
\phantomsection

\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}